\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,booktabs}
\usepackage[margin=1.15in]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Fleming-Viot limits for cycles of Luce and Mallows permutations},pdfauthor={Adam Guetz}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\E}{\mathbb E}
\renewcommand{\Pr}{\mathbb P}
\newcommand{\F}{\mathcal F}
\newcommand{\one}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\BL}{d_{\mathrm{BL}}}
\newcommand{\id}{\mathrm{Id}}

\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\definecolor{ocean}{HTML}{006B70}
\definecolor{rust}{HTML}{A64217}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\dd}{\,\mathrm{d}}
\title[Fleming--Viot limits for cycles]{Fleming--Viot limits for cycles of\\ Luce and Mallows permutations}
\author{Adam Guetz}
\thanks{Learned Response Labs; ORCID \href{https://orcid.org/0000-0003-0105-4628}{0000-0003-0105-4628}; \texttt{\href{mailto:learnedresponselabs@gmail.com}{learnedresponselabs@gmail.com}}. See ``A note on process'' for authorship and review status.}
\date{December 19, 2026}

\begin{document}

\begin{abstract}
How large are the cycles of a random ranking when typical displacements
are of order $\sqrt n$? The ranked cycle proportions of two models,
fast-first Luce and ordinary Mallows, have a common limit. The limit consists of the atom masses of a stationary
Fleming--Viot process averaged over a finite time interval. The average
retains the identity of each type across time. The argument follows
any fixed number of labels. In Mallows only two endpoint ages need to
mix at a time. In Luce a swap at a random cut turns a closing rate into
a merger rate. Both arguments use estimates from a companion manuscript.
The resulting sampling rule distinguishes the limit from independent
Poisson--Dirichlet partitions on Poisson intervals. In a subsequent
large-window limit, the mean-normalized size of a tagged cycle has
a gamma mixture law indexed by the zeros of $J_0$. On a common
diffusion path the scaled counting profile converges almost surely
to the radial Dirichlet heat trace of a disk.
\end{abstract}
\maketitle

\section{One law for two random rankings}

Two labels a distance $u$ apart on the unit interval share a cycle
with limiting probability $\frac12 e^{-2\tau u}$ in the two models
below, according to the calculation in~\cite{W}. There is a simple
way to obtain that answer. Cut the interval at the points of a
Poisson process of rate $2\tau$. Within each piece sample from an
independent Poisson--Dirichlet partition of parameter one. The two
labels must escape a separating cut, then agree with probability
one half. Even the probability that three labels agree comes out
right. Four labels reveal what this description misses.

Take four fixed interior positions in increasing order. Multiply
their successive gaps by $2\tau$ to obtain $A,B,C$. Write $i\sim j$
when the corresponding labels share a cycle. In the proposed limit,
\[
 \operatorname{Cov}(\one_{\{1\sim2\}},\one_{\{3\sim4\}})
 =\frac{e^{-A-C-4B}}{24}
 \qquad\text{(Corollary~\ref{cor:cov}).}
\]
The cut model gives $e^{-A-B-C}/24$. The two laws agree at zero
middle gap but predict different rates of decay as that gap grows.

We study permutations $\sigma$ of $[n]$. Write $L_1\ge L_2\ge\cdots$
for the cycle lengths padded by zeros. The two parameter conventions are
\begin{center}
\begin{tabular}{lll}
\toprule
Law & Critical scaling & Window parameter\\
\midrule
Fast-first Luce & $nd_n^2\to\kappa^2$ & $\tau=6\kappa^2/\pi^2$\\
Ordinary Mallows & $n\delta_n^2\to\kappa^2$ & $\tau=3\kappa^2/\pi^2$\\
\bottomrule
\end{tabular}
\end{center}
Here $\kappa\in(0,\infty)$ and the spacings are positive. In Luce,
$\sigma(i)$ is the increasing rank of an independent exponential
clock of rate $e^{-d_n i}$~\cite{Luce,Plackett}. In Mallows the
probability of $\sigma$ is proportional to
$q^{\mathrm{inv}(\sigma)}$, $q=e^{-\delta_n}$~\cite{Mallows}.
The same value of $\tau$ thus corresponds to different spacings.

Take a stationary neutral Fleming--Viot diffusion $X$ on probability
measures on $[0,1]$ with uniform base, concentration one and the
clock specified in Section~\ref{sec:dual}. Set
\[
 Y_\tau=\frac1{4\tau}\int_0^{4\tau}X_t\dd t,\qquad
 \Lambda_\tau=\rank\bigl(Y_\tau\{z\}:Y_\tau\{z\}>0\bigr).
\]
Equivalently one can average $\widetilde X_t=X_{2t}$ over $[0,2\tau]$.
The rate $2\tau$ below is per \emph{ordered} pair per unit label
distance. One must average before ranking. A type that is largest at one time
may be second largest later. It contributes both masses to its own
time integral.

\begin{theorem}[Ranked cycles]\label{th:rank}
Under either scaling, $Y_\tau$ is almost surely purely atomic and
\[
 (L_i/n)_{i\ge1}\ \Longrightarrow\ \Lambda_\tau
 \qquad\text{in }\ell^1 .
\]
\end{theorem}

The proof rests on the original-law estimates of~\cite{W},
listed in Sections~\ref{sec:inputs} and~\ref{sec:luce}. We give the
stronger spatial statement first. An open block is a set of marks on
a path that can still be joined to other paths. A frozen block has
already closed into a cycle.

\begin{theorem}[Serial sampling]\label{th:serial}
Fix $m$ distinct positions in $(0,1)$ and mark their labels
$\lfloor nx\rfloor$. The partition by cycles converges in distribution
to the following random partition. Scan in increasing position for
Mallows and decreasing position for Luce.
\begin{enumerate}
\item At each mark insert one open singleton.
\item Between marks, every ordered pair of open blocks rings at rate
$2\tau$ per unit distance. A diagonal ring freezes the block. A ring
between distinct blocks merges them into one open block.
\item At the last mark take a uniform permutation of the open blocks,
conditionally on the state. Join blocks on each of its cycles. Keep
all frozen blocks separate.
\end{enumerate}
For Mallows the approximation at the actual scaled positions holds
uniformly for distinct labels in any fixed closed bulk interval
$[\eps n,(1-\eps)n]$, $0<\eps<1/2$. More precisely, for fixed
$m$ the supremum of the total variation error over such deterministic
tuples tends to zero, even for adjacent labels.
\end{theorem}

\subsection*{Relation to earlier work}
Gladkich and Peled~\cite{GP} identified the Mallows cycle scale and
developed the square exposure used below. For the Luce temperature
path see~\cite{Cycles}. The technical companion~\cite{W} gives the
two-point kernel and proposes the marked-path dynamics. Its single-arc
endpoint argument is extended in Sections~\ref{sec:inputs}--\ref{sec:completion}
to the full partition of any fixed sample. In Luce the crucial
additional step is Lemma~\ref{lem:switch}. Mallows requires
mixing only the two endpoints in a specified interaction. In Luce
we instead exchange origins while fixing the first landing and its
time. Section~\ref{sec:bessel} converts the moment recursion into
an explicit law for a tag and a counting formula for all large cycles. The diffusion and its
sampling dual are classical~\cite{EK,EG}. The question here is
whether the two permutation exposures lead to that dual.

\section{From marked paths to a random mass partition}\label{sec:dual}

\subsection*{A common convergence criterion}
With a fixed set of introduced marks, write $z$ for their partition
with open and frozen flags. Let $T_{UV}$ be the change caused by a
ring of open blocks $U,V$. Define
\[
 (Qg)(z)=\sum_{U,V\ {\rm open\ in}\ z}
 [g(T_{UV}z)-g(z)].
\]
There are $r^2$ terms for $r$ open blocks, including both orientations
of each merger. Below we propagate \emph{unconditional} rows of state
masses. A one-step projected Markov property at finite $n$ is unnecessary.

\begin{lemma}\label{lem:mesh}
Suppose introductions and final completion have the specified kernels
up to $o(1)$ in joint masses with the current state. On each fixed
mesh between introductions suppose that on a step of length $u$,
for each starting state event $B$ and ordered open pair,
\[
 \Pr(B,\text{ first ring is this pair within the step})
 =2\tau u\Pr(B)+O_m(u^2)+o_n(1).
\]
Suppose also that two or more rings cost $O_m(u^2)+o_n(1)$.
The constants may depend on the bulk interval and scaling, uniformly
over steps. Then the serial limit holds.
\end{lemma}
\begin{proof}
Sum the changes over the finitely many states. Up to row $\ell^1$
error $O_m(u^2)+o_n(1)$ the update is multiplication by
$\id+2\tau uQ$, hence also by $\exp(2\tau uQ)$. The latter and all
insertion and completion kernels contract row errors. Take $n$ to
infinity on a fixed mesh containing the marks, then send the maximum
step to zero, using $\sum u^2\le\max u$. The matrix exponentials
compose exactly within each gap.
\end{proof}

\subsection*{The diffusion clock}
Write $\mu f=\int f\dd\mu$ and let $\nu$ be uniform on $[0,1]$.
We use the weakly continuous version of the neutral process
of~\cite{EK,EG}, stationary with Dirichlet process law of base $\nu$.
On products of continuous tests its generator is
\begin{align*}
 {\mathcal A}\prod_i\mu f_i
 &=\sum_{i<j}\bigl[\mu(f_if_j)-\mu f_i\,\mu f_j\bigr]
                 \prod_{l\ne i,j}\mu f_l\\
 &\quad+\tfrac12\sum_i(\nu f_i-\mu f_i)\prod_{l\ne i}\mu f_l .
\end{align*}
Thus a live block carries the product of its tests. Each unordered
pair merges at rate one and each live block freezes at rate $1/2$,
integrating its product against $\nu$. This gives semigroup duality
directly. All products obtained by merging or integrating blocks lie
in a finite invariant span, on which the two evolutions solve the
same linear system with the same initial data.

Given $X$, sample types independently at times $4\tau(1-x)$ in
Mallows and $4\tau x$ in Luce. Starting at the latest time, integrate
backwards to the next sample and multiply in its test, by the Markov
property. The order is precisely the scan in Theorem~\ref{th:serial}.
Per unit distance an unordered pair therefore merges at rate $4\tau$
and a lineage freezes at rate $2\tau$. At the earliest time the
Dirichlet sampling rule gives a partition of the $r$ remaining
factors with probabilities
\[
 \frac1{r!}\prod_{B} (|B|-1)! .
\]
Indeed a new draw has base weight one and each observed type has
weight its multiplicity, by the Dirichlet mixed moments. These
coefficients count cycles of uniform permutations. Independent base
draws are distinct almost surely. Product tests determine the joint
law on the compact cube and hence its equality patterns.

\subsection*{A common countable support}
Put $M_s=X_{4\tau s}$, $p_s(z)=M_s\{z\}$. At any fixed time the
law is purely atomic almost surely, since the probability of a new
type after $k$ draws is $1/(k+1)$ and bounds the expected diffuse
mass. Two samples at different times agree with probability
$e^{-2\tau|s-t|}/2$, by survival of one block followed by uniform
completion of two. Consequently
\[
 \E\sum_z(p_s(z)-p_t(z))^2=1-e^{-2\tau|s-t|}.
\]
Let $D$ be the union of the atoms at dyadic times in $[0,1]$.
Approximate each fixed $s$ by dyadic $t$. The expected squared mass
sum at $s$ outside $D$ vanishes by this identity. Hence $M_s(D)=1$
almost surely for each fixed $s$. Weak path continuity gives joint
measurability of $M_s$. The map $(\mu,z)\mapsto\mu\{z\}$ is Borel
by shrinking balls, so the random set $D$ has measurable graph by
the countable union defining it. Integrating the graph indicator
against the kernel $M_s$ gives jointly measurable $M_s(D)$.
Tonelli now yields $Y_\tau(D)=1$ almost surely.

\begin{proof}[Proof of Theorem~\ref{th:rank} given Theorem~\ref{th:serial}]
Sample iid uniform positions. Rounding down with truncation at one
costs at most $1/n$ in total variation per label compared with an
iid uniform discrete label. Almost every fixed position vector is
distinct and interior. Bounded convergence therefore gives convergence
of the sampled partitions. Integrating out the positions in the
diffusion description gives iid draws from $Y_\tau$ conditional on $X$.

On decreasing nonnegative sequences of sum at most one with the
compact coordinate topology, $S_j(p)=\sum_i p_i^j$ is continuous for
$j\ge2$, by the tail bound $(N+1)^{1-j}$. Mixed moments are the
probabilities that specified disjoint groups of labels each fall
in one cycle, allowing different groups to agree. These moments
therefore converge. The functions separate points since the measure
$\sum_i p_i\delta_{p_i}+(1-\sum_i p_i)\delta_0$ has positive-order
moments $S_{j+1}$ and recovers every positive multiplicity.
Stone--Weierstrass gives weak convergence in the coordinate topology.
At a vector of sum one the identity into $\ell^1$ is continuous
by truncation of the tail. The preceding support argument gives
the result by the continuous mapping theorem.
\end{proof}
\section{The cut and the two endpoint ages}\label{sec:inputs}

In this section and the next two we use ordinary Mallows. Write
$\delta=\delta_n$, and take $m$ labels $i_1<\cdots<i_m$ in the bulk.
The argument follows several marked arcs at once. The central
point is that the number of states grows with $m$, but each transition
rate requires mixing only one head and one tail.

Write $\F_t$ for the information in the exposed square $[t]^2$.
The first vertex of an arc is its \emph{tail}, missing an incoming
edge, and the last is its \emph{head}, missing an outgoing edge.
There are $m_t$ arcs. At step $t+1$ an old head may feed the new
vertex and an old tail may receive its image. Given $\F_t$ these
choices are independent, even when both ends belong to one arc.
For either list in increasing label order the probabilities are
\begin{equation}\label{eq:choice}
 d_t(j)=q^j\frac{1-q}{1-q^{n-t}}\quad(0\le j<m_t),\qquad
 d_t(\varnothing)=\frac{q^{m_t}-q^{n-t}}{1-q^{n-t}}.
\end{equation}
Here $j$ is the rank starting at zero. The endpoint formula is
\cite[Lemma~4.1, (52)]{GP}, with numbering from the second arXiv
version. Summing the geometric series gives the null probability
by subtraction, and independence extends to the null choices by
complements.

All estimates at deterministic cuts are uniform in the bulk, enlarged
when needed to $[\eps n/2,(1-\eps/2)n]$. In this interval
$q^{n-t}=o(1)$, so any specified endpoint has probability at most
$2\delta$ for large $n$. For the probability that a new vertex $v$ is
already in a closed cycle at its debut we have
\[
 \Pr(\max C_v=v)\le \frac{1-q}{1-q^{n-v+1}}\le 2\delta
\]
by \cite[Proposition~4.2]{GP}. This includes a fixed point and a
closure through an old arc. Also $|m_{t+1}-m_t|\le1$ by
\cite[Proposition~3.3]{GP}.

\subsection*{Selection and replacement}
The following inputs are the single-arc estimates from the proof of
the Mallows window theorem in~\cite{W}. For a vertex $i\le t$ put
$x_t(i)=\delta(t-i)$ and set $r(x)=(1+e^{-x})^{-1}$.
Lemma~A.5 of~\cite{W} gives $\delta m_t\to\log 2$ in probability
and, for either endpoint list with ranks $j(i)$,
\begin{equation}\label{eq:rank}
 \E\max_i\left|\delta^{-1}d_t(j(i))-r(x_t(i))\right|=o(1).
\end{equation}
Indeed the maximum, taken as zero for an empty list, tends to zero
in probability and is bounded by the endpoint estimate above.

If a specified head is chosen, the opposite choice determines the
next head of its path unless the path closes. A null tail gives the
new vertex, of age zero. Choosing the tail of another arc gives
the head of that arc, one step older. Write $\Delta_x$ for unit mass
at $x$ and form the probability measure
\[
 R_t^h=d_t(\varnothing)\Delta_0+
 \sum_{P}d_t(j(\operatorname{tail}P))\,
             \Delta_{x_t(\operatorname{head}P)+\delta},
\]
summing over all open arcs $P$. In particular the term for the
chosen head's own arc stays in the sum, even though that choice
would close it. Interchange heads and tails to define $R_t^\ell$.

Let $\rho$ be the law of the position just before the first strict
descent below zero of the walk from zero with independent increments
of density $r'$ on $\mathbb R$, as in Lemma~A.7
of~\cite{W}. For probability measures use the distance $\BL$ given
by the supremum of absolute integral differences over tests bounded
by one with Lipschitz constant at most one. Lemma~A.8 of~\cite{W} at
a deterministic cut gives
\begin{equation}\label{eq:replace}
 \E\bigl[\BL(R_t^h,\rho)+\BL(R_t^\ell,\rho)\bigr]=o(1).
\end{equation}

\subsection*{Mixing of the two ages}
For $0<\delta<1$ and $x\ge0$ put
\[
 P_\delta f(x)=(1-\delta r(x))f(x+\delta)+\delta r(x)\rho(f),
 \qquad K=P_\delta\otimes P_\delta,
\]
where $\rho(f)=\int f\,d\rho$. Write $F(x,y)=r(x)r(y)$ and
$\lambda=6/\pi^2$. Lemma~A.9 of~\cite{W}
gives, for fixed $L>0$ and $H=\lfloor L/\delta\rfloor$,
\begin{equation}\label{eq:mix}
 \limsup_{n\to\infty}\|K^H F-\lambda\|_\infty\le 2e^{-L/2}.
\end{equation}
The two coordinates evolve independently in $K$. The argument below
never assumes independence of the two actual ages.

Put $\eta=\lambda\delta^2$, so $n\eta\to 2\tau$.

\section{Mallows propagation between marks}\label{sec:rates}
Take any gap $[u,v]=[i_j,i_{j+1}-1]$ between introductions.
The state $Z_t$ partitions the marks so far according to their
components, with each block flagged open or closed. Call the arc
of an open block active. For an ordered pair $U,V$ of open blocks
in state $z$, let $T_{UV}z$ close $U$ if $U=V$, and otherwise
replace the two blocks by their open union. This is just the effect
of choosing the head of $U$ and the tail of $V$ at step $t+1$.
Every change of state is of this form. With $k\le m$ active arcs the
conditional probability of a change is at most
$4k^2\delta^2\le4m^2\delta^2$ by~\eqref{eq:choice}.

Fix $G\in\F_u$, a state $z$, and $U,V$ open in $z$. We shall follow
one head and one tail only, even if there are $m$ active arcs.
Put
\[
 I_t=\one_G\one_{\{Z_t=z\}},\qquad w_t(z)=\E I_t.
\]
On this event let $X,Y$ be the ages of the head of $U$ and the tail
of $V$ at cut $t$, with selection probabilities $\alpha,\beta$.
Take arbitrary ages and zero probabilities elsewhere. Write
$\mu_t(g)=\E[I_t g(X,Y)]$. The mass on $G$ moving from $z$ by this
particular ordered choice is
\begin{equation}\label{eq:flux}
 f_t(z,U,V)=\E[I_t\alpha\beta]
           =\delta^2\bigl(\mu_t(F)+o(1)\bigr).
\end{equation}
The first equality uses conditional independence at the cut.
For the second, both scaled probabilities are bounded by two,
and~\eqref{eq:rank} controls the error even for these randomly
selected endpoints. Since $I_t\le1$, the error is uniform in $G$.

The estimate needed over the whole gap is
\begin{equation}\label{eq:sum}
 \sum_{t=u}^{v-1}\bigl|f_t(z,U,V)-\eta w_t(z)\bigr|=o(1).
\end{equation}
A bound of order $\delta^2$ per step would be insufficient here.
It will suffice for following the ages over $H$ steps, since
$H\delta^2\le L\delta$.

\subsection*{One step, allowing entry and exit}
For $\|g\|_\infty\le1$ and $\Lip(g)\le D$ in the sum distance on
$[0,\infty)^2$, the comparison is
\begin{equation}\label{eq:step}
 \bigl|\mu_{t+1}(g)-\mu_t(Kg)\bigr|=o_D(\delta)
\end{equation}
uniformly in the test, past event, state and ordered pair, for fixed
$D$. First, the contribution to $\mu_{t+1}$ from paths entering
$z$ from another state costs at most $4m^2\delta^2$. In particular
there is no need to know the ages at which a merger enters $z$.

On $G$ in state $z$, set $x'=X+\delta$, $y'=Y+\delta$.
Consider the conditional mean
\begin{equation}\label{eq:proxy}
 \begin{aligned}
 &(1-\alpha)(1-\beta)g(x',y')\\
 &\qquad+\alpha\int g(h,y')\,R_t^h(dh)
         +\beta\int g(x',l)\,R_t^\ell(dl).
 \end{aligned}
\end{equation}
This counts the shifted test when neither tracked end is chosen.
For each tracked end chosen it counts one replacement test using
the actual opposite choice. Independence in~\eqref{eq:choice}
allows the entire opposite list in each integral.

On a step preserving $z$ the count is exact. If the tracked head
alone of the two is chosen, the tail choice is null or belongs to
an unmarked arc. The tracked tail stays at its vertex, even for
$U=V$. If the tracked tail alone is chosen, a null head gives tail
age zero and an unmarked head gives the age of its arc's tail
plus $\delta$, leaving the tracked head in place. When neither is
chosen, attachments at the other ends of their paths leave both
tracked vertices in place. These descriptions include a one-vertex
arc whose head and tail coincide. Choosing both tracked ends always
changes state. On any departure from $z$ the count has absolute
value at most two and the true contribution to $\mu_{t+1}$ is zero.
The cost of departures is therefore at most $8m^2\delta^2$.

After multiplication by $I_t$ and expectation, replacing the two
measures in~\eqref{eq:proxy} by $\rho$ costs at most
\[
 2\delta\max(1,D)\,\E\bigl[\BL(R_t^h,\rho)+\BL(R_t^\ell,\rho)\bigr]
 =o_D(\delta).
\]
The supremum in the distance covers the random sections of the test
before taking the expectation. Replacing $\alpha,\beta$ by
$\delta r(X),\delta r(Y)$ costs $o(\delta)$ by~\eqref{eq:rank}.
Finally each single replacement term still includes the simultaneous
choice. Subtract its contribution from each term and insert the
double replacement with law $\rho\otimes\rho$. The three corrections
cost at most $3\delta^2$ in all and yield $K$.
This gives~\eqref{eq:step}.

\subsection*{From the short comparison to the whole gap}
For $0\le j\le H$, $K^jF$ is the product of two copies of $P_\delta^j r$.
Each is bounded by one and has Lipschitz constant at most
$(1+2j\delta)\Lip(r)$. Indeed, for $|f|\le1$, comparing the shifts
at a common coefficient costs at most $\Lip(f)$ in Lipschitz norm.
The coefficient difference multiplies reset minus shift, adding at
most $2\delta\Lip(r)$. The product has the same bound in sum
distance. Thus a single $D$ depending on $L$ suffices for all these
tests.

For $t-u\ge H$, telescoping~\eqref{eq:step} gives
\[
 \begin{aligned}
 \mu_t(F)-\mu_{t-H}(K^H F)
 &=\sum_{j=0}^{H-1}
  \bigl[\mu_{t-j}(K^jF)-\mu_{t-j-1}(K^{j+1}F)\bigr]\\
 &=o_L(1).
 \end{aligned}
\]
Also $|w_t(z)-w_{t-H}(z)|\le4m^2H\delta^2$ by a union bound on
changes in either direction. Hence by~\eqref{eq:mix} the limsup
of the supremum of $|\mu_t(F)-\lambda w_t(z)|$ over these later
cuts is at most $2e^{-L/2}$. For the first at most $H$ steps,
$\delta^2$ times the sum of these differences in absolute value is
at most $(1+\lambda)H\delta^2$, even if this covers the whole gap.
By~\eqref{eq:flux} and $n\delta^2\to\kappa^2$, the limsup of
the sum in~\eqref{eq:sum} is at most $2\kappa^2 e^{-L/2}$.
Let $L\to\infty$. All errors are in absolute mass, with no division
by the probability of $G$ or of a state.

\subsection*{Propagation}
Define a matrix $Q$ on the states of the interval by its action on
columns,
\begin{equation}\label{eq:Q}
 (Qg)(z)=\sum_{U,V\ \mathrm{open\ in}\ z}
       \bigl[g(T_{UV}z)-g(z)\bigr].
\end{equation}
The sum is ordered and includes the diagonal. Write $w_t$ for the row
of masses $w_t(z)$ on $G$. Moving the exact masses in~\eqref{eq:flux}
and using~\eqref{eq:sum} gives
\[
 w_{t+1}=w_t(\id+\eta Q)+e_t,\qquad
 \sum_{t=u}^{v-1}\|e_t\|_1=o(1).
\]
Each error enters with opposite signs at the source and destination,
and there are only finitely many states and choices. Since exit
rates are at most $m^2$, $\id+\eta Q$ is stochastic for large $n$
and cannot increase the row $\ell^1$ error.

In maximum absolute row sum norm the exponential series gives
$\|\exp(\eta Q)-(\id+\eta Q)\|=O(\eta^2)$. The powers of the
exponential through $n$ have norm at most $\exp(n\eta\|Q\|)=O(1)$.
Telescoping the powers therefore costs $O(n\eta^2)=o(1)$. It follows
that
\[
 w_v=w_u\exp\bigl(2\tau (v-u) Q/n\bigr)+o(1),
\]
since $n\eta\to2\tau$ and the exponential has bounded derivative
on this bounded time range. This includes $v=u$. Restoring the one
omitted step of scaled time at a debut costs $O_m(1/n)$.

\section{Completion after the last mark}\label{sec:completion}

\subsection*{Introducing a mark}
At any introduction, with $k\le m$ active arcs before the step,
the probability of touching any of their ends is at most $4k\delta$,
and a closed debut has probability at most $2\delta$. Off this union
the state acquires one new open block consisting of the new mark alone.
The path itself may already contain many unmarked vertices. Thus on
any past event one can add this block deterministically at an
$\ell^1$ cost of at most $2(4m+2)\delta$ in the row of masses.
Indeed, couple with the actual step and charge two whenever the
states differ.

\subsection*{The permutation on the active paths}
Fix a state at $i_m$ with $k\le m$ active arcs. Contract each of
these paths to its mark block and read off their cyclic order in
the completed permutation, deleting all other vertices. This gives
a permutation $\Pi$ of the $k$ blocks. Equivalently, from each
active head follow the completed cycle to the first active tail
encountered. Each exposed path is consecutive on its cycle and can
be entered only at its tail. Thus the cycles of $\Pi$ determine
which active blocks lie together. Already closed cycles stay separate.

For any event $G_m\in\F_{i_m}$ contained in this state and each
permutation $\pi$ of its open blocks, the estimate is
\begin{equation}\label{eq:trace}
 \Pr(G_m,\Pi=\pi)=\Pr(G_m)/k!+o(1).
\end{equation}
The error is uniform in $G_m$ in absolute mass. For $k=0,1$ the
identity is exact. For $2\le k\le m$ we extend the argument for
exchange of two heads in~\cite{W}. Continue the exposure, identifying
the arcs by their mark blocks up to the first marked closure or
merger. Until then each larger active path contains exactly one
of the original active paths. Contracting the larger paths therefore
gives the same permutation $\Pi$.

\subsection*{Bringing the heads close}
Fix $0<\gamma<1$ and a positive integer $J$. Use $J$ consecutive
blocks of $m_*=\lfloor\gamma/\delta\rfloor$ steps after $i_m$.
Since $Jm_*=o(n)$ they fit in the enlarged bulk for large $n$.
By~\eqref{eq:choice} the probability of interruption by a marked
closure or merger during the search is at most
$4k^2Jm_*\delta^2=o_{\gamma,J}(1)$. At the $J$ deterministic
starting cuts the total probability of any bad start
$\delta m_t>2$ is $o_{\gamma,J}(1)$ by the crossing counts estimate.

At a good start with the paths intact the count increment bound
keeps $\delta m_t\le3$ throughout the block. A specified head then
has selection probability at least $c_0\delta$ and the null tail
has probability at least $c_0$, for an absolute $c_0>0$ and large
$n$. Indeed $q^{m_t}\ge e^{-3}$, $q^{n-t}=o(1)$ and
$1-q\ge\delta/2$ in~\eqref{eq:choice}.

Give the $k$ paths successive disjoint slots of
$\lfloor m_*/k\rfloor$ steps in a fixed order. Choose one step per
slot. At that step require the assigned head and a null tail.
The head moves to the new vertex, whose column is now occupied
so that it cannot be a fixed point. At every other step, including
leftover steps, require no marked endpoint, of conditional probability
at least $1-4k\delta$. These requirements preserve all the blocks of
marks. Distinct choices of designated steps give disjoint events.
Consequently the conditional probability of moving all the heads
into this one block of labels and keeping them there to its end
is at least
\[
 \lfloor m_*/k\rfloor^k(c_0^2\delta)^k(1-4k\delta)^{m_*-k}
 \ \ge\ c_{\gamma,k}>0
\]
for large $n$. The expression on the left tends to
$(\gamma c_0^2/k)^k e^{-4k\gamma}$.

Stop at the first block end before interruption at which the active
head labels have diameter at most $\gamma/\delta$. At every good
start on $G_m$ still searching, the conditional probability of
success in the block is at least $c_{\gamma,k}$. Iterating this
bound gives mass at most $(1-c_{\gamma,k})^J$ still searching
with no bad start or interruption. Adding the exceptional probabilities,
the mass on $G_m$ without a successful stop is at most
\begin{equation}\label{eq:failure}
 (1-c_{\gamma,k})^J+o_{\gamma,J}(1).
\end{equation}

\subsection*{Exchanging the destinations}
A successful stopping square determines all earlier squares, hence
the stop, $G_m$ and the current heads. Swapping the images of two
of these heads preserves the square since both images exceed the cut.
If their ranks among all open heads differ by $d$, the absolute
change in inversion count is at most $2d-1$. Rows outside the two
positions and the interval between them have unchanged combined
comparisons with the two rows. So do intervening rows whose images
are exposed. This leaves the mutual comparison and at most two
comparisons for each of $d-1$ intervening open heads. The rank
distance is at most the label diameter, so the ratio of Mallows
weights lies between $e^{-2\gamma}$ and $e^{2\gamma}$.

Cutting the outgoing edges of all the active heads leaves the
stretches from their former images to the next active tails fixed.
Exchanging two images thus exchanges exactly the corresponding
destinations of $\Pi$. The exchange is a bijection between the two
sets of completions and preserves the stopping information. Fixing
one destination at a time relates any two permutations by at most
$k-1$ swaps. All permutations therefore occur, and conditional on
the successful square their probabilities are within a factor
$e^{2(k-1)\gamma}$ of each other and hence of $1/k!$.

Sum over the successful squares and use~\eqref{eq:failure} on
the remainder. The absolute error in~\eqref{eq:trace} is at most
\[
 \frac{e^{2(k-1)\gamma}-1}{k!}+(1-c_{\gamma,k})^J+o_{\gamma,J}(1).
\]
Let $n\to\infty$, then $J\to\infty$, then $\gamma\downarrow0$.
This gives~\eqref{eq:trace} without requiring a lower bound on
$\Pr(G_m)$.

\begin{proof}[Proof of Theorem~\ref{th:serial} for Mallows]
Compose the gap propagators and insertions starting from the empty
state. Apply~\eqref{eq:trace} on each terminal state and take cycles.
For example, mark $i,i+1,j,j+1$ in the bulk with $j-i$ of
macroscopic order. The two within-pair propagators have $v=u$,
so each is the identity before restoring the single step of time.
The middle propagator starts with whatever ages the first two debuts
produce. No equilibration is needed between consecutive marks.

In general, the first $H$ steps of every gap together cost at most
$O_m(H\delta^2)$ in~\eqref{eq:sum}, including any gaps shorter than
$H$. The debut errors sum to $O_m(\delta)$ and the completion
search uses only the space \emph{after} the last mark. All remaining
errors were uniform in the deterministic cuts. With $m$ fixed the
state space is finite, giving the asserted total variation bound.
\end{proof}

\section{Luce paths and closing rates}\label{sec:luce}
Here $d=d_n$, $w=1/d$, $\ell=\log w$ and $n\asymp w^2$.
Multiply the first times from Section~1 by $e^{-d}$ to get
$T_i=e^{d(i-1)}Z_i$ for independent unit exponentials $Z_i$. Add to each an independent waiting time of the
same rate, giving $S_i$. Reveal these second times and the ordered
first times $t_1<\cdots<t_n$. Given the second times, the first
times are independent uniforms on their respective $(0,S_i)$.
Thus all assignments respecting deadlines $B_i=\#\{r:t_r<S_i\}$
have equal conditional probability.

\subsection*{The descending exposure}
At cut $j$ targets above $j$ have been assigned. Each $t\le j$
is the tail of a unique open path. Its head $F_j(t)$ is the row
missing an outgoing edge. Either $F_j(t)=t$ or $F_j(t)>j$. Put
\[
 U_j=\{t\le j:B_{F_j(t)}\ge j\},\quad
 A_j=|U_j|,\quad h_j^0=F_j(j).
\]
Query rank $j$ by choosing $z$ uniformly from $U_j$ and adding
$F_j(z)\to j$. Indeed any two eligible rows can exchange assignments
to the remaining ranks. Delete slot $j$. If $z=j$ the path closes.
Otherwise set $F_{j-1}(z)=h_j^0$, leaving all other surviving slots
unchanged.

Introduce mark $a$ at cut $a$ before its query. It belongs to slot
$a$ even if its path already contains unmarked vertices. There is
a marked interaction precisely when both $j$ and $z$ carry open
marks. Index it by the block at $j$ first and the block at $z$
second. There can be at most one interaction per edge.

\subsection*{Inputs from the companion}
Take a closed bulk interval with spare room on both sides of the marks.
Put $R=\lceil K w\ell\rceil$ for sufficiently large fixed $K$ and
$D=\lceil4w\log\ell\rceil$. Lemma~A.1
of~\cite{W} supplies the following simultaneous
bounds with probability tending to one.
\begin{enumerate}
\item $19w/20\le A_j\le21w/20$, $|B_i-i|\le R$ for every row,
and nonsingleton endpoints and eligible singletons lie within $R$
of the cut.
\item $|\mathcal O_j|\le Cw^{7/4}$, where
$\mathcal O_j=\sum_{t\in U_j}(F_j(t)-j)$.
\item In any $l$ successive queries the open tail of any one
marked vertex is queried at most $C(1+l/w+\ell^2)$ times.
\item In any $R$ successive queries at most $Cw/\ell^3$ have
$B_{h_j^0}<j-D$.
\end{enumerate}
Write $V_j=\sum_{t\le j}(F_j(t)-t)$ and
$\mathcal W_j=\sum_{t\in U_j}(F_j(t)-t)$. Proposition~2.3
of~\cite{W} gives $V_j/w^2\to\pi^2/12$ uniformly in probability.

For a fixed mark $a$ let $\chi_j$ indicate that its open path has
tail $j$, and $\iota_j$ that its head is eligible, both zero after
closure. Include the query causing closure. Lemma~A.4a
of~\cite{W} gives under the original law, for deterministic
bulk labels $a>b$,
\begin{equation}\label{eq:original}
 \sum_{j=b+1}^a\frac{\chi_j}{A_j}
 \left(\iota_j-\frac{\mathcal W_j}{V_j}\right)
 \longrightarrow 0\quad\text{in probability}.
\end{equation}
Use zero for the fraction at zero span. With its observable stops
the lemma bounds in mean the maximum absolute prefix error over
$b$, uniformly in deterministic $a$. In particular it follows one
vertex through mergers. The change of law in Theorem~2.7 of~\cite{W}
suppresses closure and is not used here.

\subsection*{Counting opportunities}
Use the stops of Lemma~A.4a of~\cite{W} on each vertex from its debut.
Also stop before the first observable failure of the endpoint or
candidate bounds and before exceeding any count budget in use.
These tests are made at the cut. The current tail and a bad reset
opportunity are known before the random choice.
These stops cost $o(1)$ in total by the simultaneous bounds.
All conditional estimates below use only the past.

In $l$ queries at most $C_m(1+l/w+\ell^2)$ opportunities at marked
tails occur before the stop, by summing over vertices. Each has
conditional interaction probability at most $2m/w$. Thus the
probabilities of at least one and at least two interactions are
bounded respectively by $b_l+o(1)$ and $b_l^2+o(1)$, where
\[
 b_l=C'_m\bigl(l/w^2+(1+\ell^2)/w\bigr).
\]
Index opportunities in order, setting missing indicators to zero.
Iterate the conditional bound for each pair in time order, then
charge the stop once.

A previous mark can occupy slot $a$ at introduction only by
jumping there at some $j>a$. Eligibility of slot $a$ requires
$j-a\le R$ by the endpoint bounds. In those $R$ queries there
are $O_m(1+R/w+\ell^2)$ opportunities, each with probability at
most $2/w$ of selecting that slot. A singleton block therefore
enters with probability $1-o(1)$.

\begin{lemma}[Closure of a representative]\label{lem:rep}
Take a deterministic mesh step from cut $s$ down to $t$, using
floors of fixed positions a distance $u$ apart, with no intervening
introduction. Include query $s$ and exclude query $t$. Let $B$ be
an event in the history at cut $s$ specifying a starting state.
Let $a$ represent one of its open blocks $U$, chosen at that cut
from the prescribed marks. Follow the vertex $a$ through any mergers,
even after the original block ceases to exist. Then
\[
 \Pr(B,\ a\text{ closes in the step})
 =2\tau u\Pr(B)+O_m(u^2)+o_n(1).
\]
The same estimate holds for the first interaction being $(U,U)$
within the step.
\end{lemma}
\begin{proof}
For each prescribed mark already introduced, its stopped closure
compensator on the step is $\sum\chi_j\iota_j/A_j$ up to the common
stop. Replacing $\iota_j$ by $\mathcal W_j/V_j$ costs the difference
of two stopped prefixes in~\eqref{eq:original}, the first empty if
$s=a$. For the selected representative the absolute error on $B$
is bounded by twice the sum of the prefix maxima over at most $m$
marks. Its expectation tends to zero. This uses no estimate
conditional on $B$. The compensator identity itself can be
multiplied by the indicator of $B$ and of the representative choice
because both are known at cut $s$.

For each such mark set $X_j=\chi_j(j-z)$, zero on closure,
and truncate at the stops.
Before stopping its conditional mean given the cut is
$\chi_j(\mathcal W_j-\mathcal O_j)/A_j$, by summing $j-z$ over
eligible slots. Each decrement lies in $[0,R]$ and their sum
is at most $n$. Hence the centered sum has second moment at most
$Rn=o(n^2)$. Let $l_o$ count queries of the step at which $a$ is
open just before the query, whether its tail is queried or not.
On regular histories $\sum X_j=l_o+O(R+1)$. Indeed the tail
starts and ends within $R$ of the corresponding cut while open,
and at closure its last value is the closing rank. An initially
closed vertex contributes zero.
The total offset correction is $O(w\cdot w^{7/4}/w)=o(n)$ by
the opportunity cap. Consequently
\[
 \sum\frac{\chi_j\mathcal W_j}{A_j}=l_o+o_{\Pr}(n).
\]
The summands are nonnegative. Uniform span convergence and
$n/w^2\to\kappa^2$ make the stopped closure compensator equal to
$2\tau l_o/n+o_{\Pr}(1)$. Truncation altered the replacements
only on events of probability $o(1)$. The stopped compensator is
bounded by $b_{s-t}$, so the last error tends to zero in mean,
also for a selection among these finitely many marks.

Multiply by $\one_B$ and take expectations. Stopping costs $o(1)$
for the actual closure indicator. On $B$ the expected loss of open
time divided by $n$ is bounded by $(u+1/n)$ times the probability
of an interaction. This gives the first formula. The two events
can differ on $B$ only if at least two interactions occur, which
costs $O_m(u^2)+o_n(1)$.
\end{proof}

\section{Exchanging the origins of paths}\label{sec:switch}

\begin{lemma}[Stopped exchange]\label{lem:switch}
Consider a uniform matching subject to upper deadlines, exposed
by decreasing target rank. At an observable stopping cut fix
two distinct open marked paths whose heads are eligible. Among
completions of that prefix, exchanging their outgoing destinations
preserves the first marked interaction time and its landing block,
and transposes the two names among the possible origins. This holds
also when only interactions before a given horizon are counted,
provided no new marks are introduced during the comparison.
\end{lemma}
\begin{proof}
Contract each marked path at the cut. In a completion follow each
active head to the first active tail encountered, passing through
any unmarked paths. The resulting segments biject origins with
landings. Each contains an unrevealed edge, even if it returns to
its own block. The first interaction is exactly the first completed
segment. Earlier contact would exhibit a complete segment between
consecutive marked paths. Conversely a complete segment joins its
two endpoints or closes their common path.

A segment completes at the \emph{minimum} of its unrevealed target
ranks. These minima are distinct, and the largest minimum is
reached first in the descending scan. At the completing edge the path
with tail at the queried rank carries the landing block, and the
chosen head carries the origin. Both paths may have extended since
the stopping cut.
Swapping the first destinations leaves every subsequent stretch
fixed and preserves the set of target ranks indexed by each landing
block, including the target of the first edge. Thus it preserves
the earliest completion and transposes origins. Both rows can take
every remaining rank. The operation is an involution preserving
conditional mass, since it preserves the prefix and hence the stop.
In particular the comparison may retain an event known at the start
of the search. It does not condition on any later cap test.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small]
\foreach \pos/\lab in {0/Before,6.35/After}{
\begin{scope}[shift={(\pos,0)}]
\node at (2.5,1.8) {\textsc{\lab}};
\foreach \y/\name/\ranks/\col in {1/U/{9,7}/ocean,0/V/{8,4}/rust}{
\node at (0,\y) {$\name$};
\node[draw=\col,rounded corners=2pt,text=\col,minimum width=1.55cm] (s\name) at (2.8,\y) {$\{\ranks\}$};
\draw[->,thick,\col] (s\name.east)--(4.65,\y);
\node at (4.95,\y) {$\name$};}
\ifdim\pos pt=0pt
\draw[thick,->,ocean] (.28,1)--(sU.west);
\draw[thick,->,rust] (.28,0)--(sV.west);
\else
\draw[thick,->,ocean] (.28,0)--(sU.west);
\draw[thick,->,rust] (.28,1)--(sV.west);
\fi
\node at (0,-.6) {\scriptsize origin};
\node at (2.8,-.6) {\scriptsize remaining targets};
\node at (4.95,-.6) {\scriptsize landing};
\end{scope}}
\end{tikzpicture}
\caption{A closure becomes a merger. With two active paths, the
segment landing at $U$ finishes at query 7, before the segment
finishing at 4. The switch changes its origin from $U$ to $V$.
The boxes list target sets, irrespective of traversal order.}
\end{figure}

\begin{lemma}[Finding the cut]\label{lem:cut}
For a specified pair of open blocks at the start of a fixed positive
mesh step, except on an event of absolute probability $o(1)$, a
simultaneous eligibility cut occurs before any interaction within
the first $o(n)$ queries. The same holds after the last introduction
using the remaining bulk.
\end{lemma}
\begin{proof}
Try $R$ queries of burn-in followed by $D$ more. Interrupt on any
marked interaction or observable stop. At each fresh start a marked
head has label at least the starting cut, since a marked singleton
can occur only at debut. An unchanged head therefore has sufficient
deadline after burn-in. At a reset in query $j$ the new head is
$h_j^0$. Stop before exceeding $Cw/\ell^3$ opportunities with
$B_{h_j^0}<j-D$ during burn-in. Each has conditional probability
at most $4/w$ of selecting either designated head. From any intact
start the chance of a bad reset before interruption or stop is
therefore at most $4C/\ell^3$. Absent these exceptions both deadlines
are at least the new cut minus $D$.

For the next $D$ queries avoid selecting either designated head.
Continued avoidance has conditional probability at least $1-4/w$
per step. Absent interruption, the head labels persist even when
their own tails jump. Both are eligible at the end, including
equality of a deadline with the cut.
For the sole purpose of bounding search failure count interruption
or a cap stop as absorption. Starting intact, the conditional
probability of finding the cut or absorbing in this attempt is at least
\[
 (1-4C/\ell^3)(1-4/w)^D\ge\ell^{-18}
\]
for large $w$. Indeed after a good burn-in avoidance or absorption
has probability at least $(1-4/w)^D$ by induction. A failed burn-in
without interruption may spend the remaining $D$ queries and try again.

Use $\lceil\ell^{20}\rceil$ attempts, taking the first successful
end cut. Failure without absorption costs at most $e^{-\ell^2}$.
The total length is $O(w\ell^{21})=o(n)$, so the probability of
interaction during the search is $o(1)$ by Section~\ref{sec:luce}.
All stops are charged once by the simultaneous regularity bounds.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:serial} for Luce]
For landing $U$ and origins $U,V$, apply Lemma~\ref{lem:switch}
at the cut of Lemma~\ref{lem:cut}. Sum over successful prefixes,
imposing no future regularity or cap tests on the paired completions.
Since there was no earlier interaction, the first $(U,U)$ and
$(U,V)$ masses agree up to $o(1)$ on the starting state.
Lemma~\ref{lem:rep} and the two-hit bound now give the hypotheses
of Lemma~\ref{lem:mesh} between introductions.

For terminal completion each such switch acts by a transposition
on the origins of the trace permutation defined in
Section~\ref{sec:completion}. Traces differing by that transposition
have equal mass up to $o(1)$ on the starting state. Different pairs
may use different searches. Transpositions generate the finite group,
so each trace has mass $1/r!$ times the state mass up to $o(1)$
for $r$ open blocks. For $r\le1$ this is immediate. This verifies
the last kernel and completes the argument.
\end{proof}

\section{What four labels detect}\label{sec:four}

Measure the successive gaps of four ordered positions in units of
$2\tau$, calling them $A,B,C$. Write $P_{ij,kl}$ for the probability
that $i,j$ agree and $k,l$ agree in the limiting partition, allowing
all four to agree. Set
\[
 s=e^{-4B},\qquad b=\tfrac23(e^{-B}-s).
\]
Starting with two open blocks, $s$ is the probability of no event
through the middle gap. The probability of merging and staying
open is $b=\int_0^B 2e^{-4t}e^{-(B-t)}\dd t$.

\begin{corollary}\label{cor:four}
In either model the limiting probabilities are
\begin{align*}
 P_{12,34}&=e^{-A-C}(1/4+s/24),\\
 P_{13,24}=P_{14,23}&=e^{-A-C}(7s/24+b/3),\\
 \Pr(1\sim2\sim3\sim4)&=e^{-A-C}(s/4+b/3).
\end{align*}
\end{corollary}
\begin{proof}
Use scan order, as reversing all four names preserves each pairing.
For the first two lines we give the completion calculation. For desired pairs $xy,z4$ let $g$ be success if
4 enters immediately after 3. Uniform completion gives the table
below. Parentheses denote a frozen block. The last column sums
over all ordered rings, with multiplicity.
\begin{center}
\begin{tabular}{lccr}
\toprule
State & $g$ & Rings & Successor sum\\
\midrule
$x,y,z$ & $7/24$ & 9 & $2(1/2)+4(1/3)$\\
$xy,z$ & $1/2$ & 4 & $1/2+2(1/2)$\\
$xz,y$ or $yz,x$ & $1/3$ & 4 & $2(1/2)$\\
$xyz$ or $(xy),z$ & $1/2$ & 1 & 0\\
\bottomrule
\end{tabular}
\end{center}
Indeed six four-cycles and one double transposition work in the
first row. In the third row all three surviving blocks after insertion
must share a cycle. Omitted states stay impossible. Thus $Qg=-g$,
so waiting through $C$ multiplies $g$ by $e^{-C}$.

The first mark must survive $A$. For crossing and nested pairs only
the two middle outcomes of masses $s,b$ can succeed. For adjacent
pairs a merged block may also freeze. The probability of merging
before any freeze by time $B$ is $(1-s)/2$, and either status
of that merged block gives payoff $1/2$. This gives both pairing
formulas.

For all four to agree, any freeze before the last introduction
kills success. With $i$ live blocks and one mark still to enter
the immediate payoff is $f(i)=1/(i+1)$. In scaled time the killed
generator is
\[
 {\mathcal K}f(i)=i(i-1)f(i-1)-i^2f(i)=-f(i)
\]
with the first term omitted at one. Thus the final wait again
costs $e^{-C}$. At the third introduction the two middle outcomes
give respectively three and two live blocks.
\end{proof}

\begin{corollary}\label{cor:cov}
In either model the adjacent pair events have limiting covariance
\[
 \operatorname{Cov}\bigl(\mathbf 1_{\{1\sim2\}},\mathbf 1_{\{3\sim4\}}\bigr)
 =\tfrac1{24}\,e^{-A-C-4B}.
\]
For Mallows this holds uniformly for distinct labels in any fixed
closed bulk interval, including adjacent labels.
\end{corollary}
\begin{proof}
Each pair shares a cycle with limiting probability $e^{-A}/2$ and
$e^{-C}/2$ respectively, so subtract $e^{-A-C}/4$ from the first line of
Corollary~\ref{cor:four}. Uniformity for Mallows follows from the
uniform clause of Theorem~\ref{th:serial}.
\end{proof}

To see the comparison, the cut model needs no cut in either outer
gap, an event of probability $e^{-A-C}$. Given this, a cut in the
middle gap puts the pairs in independent pieces, with joint success
probability $1/4$. Without a middle cut all four sample one
partition. Seven of the $24$ permutations succeed, the six
four-cycles and $(12)(34)$. Hence the cut-model covariance is
\[
 e^{-A-C}\left(\frac{1-e^{-B}}4+\frac{7e^{-B}}{24}-\frac14\right)
 =\frac{e^{-A-B-C}}{24}.
\]

For three marks the same payoff gives $e^{-2\tau(x_3-x_1)}/3$,
as does independent Poisson segmentation. For four, subtracting
its all-equal probability $e^{-A-B-C}/4$ gives
\[
 \frac{e^{-A-C}}{36}\bigl(e^{-4B}-e^{-B}\bigr)<0
 \qquad (B>0).
\]
This difference survives even if we discard all spatial information.
Put $H_j=\sum_i(L_i/n)^j$. For the outer gap sum $u$ and middle gap
$v$ in ordinary position units define
\[
 I_k=\int_0^1\int_0^{1-u}24u(1-u-v)e^{-2\tau(u+kv)}\dd v\dd u .
\]
The density follows by integrating the ordered uniform density over
the starting position and the split of $u$. Hence
\begin{align*}
 \lim_n\E H_4 &= 2I_1/9+I_4/36,\\
 \lim_n\E H_2^2 &= I_0/12+4I_1/27+13I_4/216 .
\end{align*}
The first event requires a single cycle. The second averages the
three pairings with equal weights. The segmentation value for
$\E H_4$ is $I_1/4$. The direction of the discrepancy agrees with
the large-$\tau$ numerical observation in~\cite[Section 4]{W}.
This comparison gives no finite-size error estimate.

\section{A cycle tagged at an interior position}

For $x\in(0,1)$ let $S_\tau(x)$ denote the limiting fraction of
labels in the cycle through $\lfloor nx\rfloor$. To see existence,
sample $k$ further uniform labels. Conditional on the permutation,
the probability they all join the tag is the $k$th power of its
cycle fraction. Theorem~\ref{th:serial} and the rounding argument
of Section~\ref{sec:dual} give convergence of all moments. These
determine a law on $[0,1]$. In particular
\[
 \E S_\tau(x)=\frac{2-e^{-2\tau x}-e^{-2\tau(1-x)}}{4\tau}.
\]

\begin{theorem}[An iterated limit]\label{th:tag}
As $\tau\to\infty$, $2\tau S_\tau(x)$ converges in law and moments
to a mean-one random variable $Z$ independent in law of $x$ and
of the choice of model. The same limit holds for normalization
by the mean and for a uniform tag in a fixed interior interval.
For $f(i)=1/i$ and $(Tg)(i)=\sum_{j=1}^i g(j+1)/(ij)$,
\[
 \E Z^k=(k+1)!(T^k f)(1),\qquad k\ge0 .
\]
In particular the first five positive moments are
$1,2,11/2,19,473/6$.
\end{theorem}
\begin{proof}
Before the last mark a freeze prevents all marks from agreeing.
The killed chain of Corollary~\ref{cor:four}, started at $i$,
reaches $j\le i$ with probability $j/i$ by multiplying successive
merger probabilities $(r-1)/r$. Its mean stay there is $1/j^2$.
Thus its integrated transition mass is $1/(ij)$. Following that
gap by one introduction gives exactly $T$. With $i$ blocks at
the end, uniform completion puts them in one cycle with probability
$1/i$.

Split the integral over the $k$ test positions by the rank of the
tag in scan order. Each of the $k+1$ ranks allows $k!$ assignments
of test labels. Change variables to consecutive gaps anchored at
$x$. Successive differences on either side give absolute Jacobian
one. Scaling gaps by $2\tau$ contributes $(2\tau)^{-k}$.
The sums of scaled gaps on the two sides are bounded by $2\tau x$
and $2\tau(1-x)$. These bounds increase to infinity. The integrand
is the nonnegative probability obtained by composing killed
transitions and insertions. Monotone convergence over the gaps
gives the displayed moment formula, initially as a limit of moments.

The row sums of $T$ are at most one. Thus $(k+1)!$ bounds each
scaled moment even before passing to the limit, uniformly in $x$.
This permits integration over a tag interval. The first moment
gives tightness, the next higher moments give uniform integrability,
and the factorial bound gives every subsequential limit a finite
moment generating function on $(-1,1)$. Uniqueness follows.
The first scaled moment tends to one, which also justifies
normalization by the mean.
\end{proof}

The third moment distinguishes $Z$ from a mean-one exponential,
whose third moment is six. For comparison, the fast-first Luce fixed-spacing
experiment in~\cite[Section 4]{W} used a tag uniform on the middle
$80\%$ of labels. Its reported third moment ratios at $d=0.05$
ranged from $5.09$ to $5.30$. Theorem~\ref{th:tag} takes $n$ to
infinity at fixed $\tau$ first. It does not predict the sampling
error or the bias in that experiment.

\section{Bessel zeros and the number of large cycles}\label{sec:bessel}

Let $j_{0,r}$ be the positive zeros of $J_0$ in increasing order
and put $\lambda_r=j_{0,r}^2/4$. A cycle sampled through a label is
weighted by its length. Removing that weight reveals a simpler
formula for the number of cycles.

\begin{theorem}[The tagged law]\label{th:bessel}
The variable $Z$ of Theorem~\ref{th:tag} has law
\[
 \sum_{r\ge1}\frac{1}{\lambda_r}\,
 \mathrm{Gamma}(2,\text{\rm rate }\lambda_r),
 \qquad
 p_Z(x)=x\sum_{r\ge1}\lambda_r e^{-\lambda_r x}\quad(x>0).
\]
\end{theorem}
\begin{proof}
With $f$ and $T$ from Theorem~\ref{th:tag} put $h_0=1$ and
$h_i(z)=i\sum_{k\ge0}z^k(T^kf)(i)$ for $i\ge1$.
Subtracting consecutive partial sums in the definition of $T$ gives
\[
 h_i-h_{i-1}=\frac{z}{i(i+1)}h_{i+1},\qquad i\ge1.
\]
There is no boundary condition to guess at infinity. All constant
terms are one. At each higher degree, summing differences from
index one to $i$ determines that coefficient from the previous degree.
Define
\[
 F_i(z)=\sum_{k\ge0}\frac{i!\,(-z)^k}{k!(i+k)!},\qquad i\ge0 .
\]
Termwise subtraction gives $F_i-F_{i-1}=zF_{i+1}/[i(i+1)]$.
Thus $h_i=F_i/F_0$ as formal series. Since $F_1=-F_0'$ and
$F_0(z)=J_0(2\sqrt z)$, the Bessel product
\cite[10.2.2, 10.21.15]{DLMF} gives
\[
 F_0(z)=\prod_{r\ge1}(1-z/\lambda_r),\qquad
 h_1(z)=-\frac{F_0'(z)}{F_0(z)}
        =\sum_{r\ge1}\frac1{\lambda_r-z}.
\]
The reciprocal zeros are summable by the linear growth of
$j_{0,r}$~\cite[10.21.19]{DLMF}, so the expansion is locally
uniform near zero. In particular $\sum_r1/\lambda_r=h_1(0)=1$.
The coefficient of $z^k$ is $\E Z^k/(k+1)!$ and equals
$\sum_r\lambda_r^{-k-1}$. These are exactly the coefficients
obtained from the proposed mixture. Moment determinacy finishes
the proof.
\end{proof}

\begin{theorem}[Counting profile]\label{th:profile}
On a common stationary diffusion path put $L=2\tau$ and
$P_{L,i}=(\Lambda_{L/2})_i$. Almost surely, simultaneously for $x>0$,
\[
 \lim_{L\to\infty}\frac1L\#\{i:LP_{L,i}>x\}
    =\sum_{r\ge1} e^{-\lambda_r x}.
\]
The right side is the heat trace on the radial subspace of the
Dirichlet Laplacian on the disk of radius two.
\end{theorem}

\begin{proof}
Use a two-sided stationary version and write $M_t=X_{2t}$.
For a type $z$ set $A_I(z)=\int_I M_t\{z\}\dd t$. Thus
$LP_{L,i}$ are the ranked positive $A_{[0,L]}(z)$.
The common countable support argument of Section~\ref{sec:dual}
on all integer intervals gives this statement for all $L>0$
on a single event of probability one.

First sample $z$ from $M_0$ conditionally on the path. For each
$R>0$, $A_{[-R,R]}(z)$ has law $2R S_R(1/2)$.
Indeed, shift the time origin to the middle of the averaging
interval and draw the other test labels at independent uniform
times. The conditional chance that all $k$ agree with the central
tag is $(A_{[-R,R]}(z)/(2R))^k$. The serial dual and the compact
moment argument of Section~9 identify the law, for either scan
direction. By monotonicity and Theorem~\ref{th:tag},
$A_{\mathbb R}(z)$ is finite almost surely for this sampled tag
and has distribution $Z$.

The stationary shift is ergodic. To see this directly, evolve any
product of bounded continuous tests of the measure by the dual in
Section~\ref{sec:dual}. After all lineages freeze the answer is
independent of the initial measure. The extinction time is finite
almost surely since each event decreases the number of active
lineages and every positive count has positive event rate. The
transition expectation therefore tends uniformly to the stationary
mean. The algebra of these products is uniformly dense in the
continuous functions on the compact space of probability measures
on $[0,1]$. By the Markov property and the Feller property this
gives mixing for continuous cylinder functions on path space
(condition the later cylinder on its first time). Their linear span
is dense in stationary $L^2$ by finite-coordinate approximation
and continuity of paths. This proves ergodicity also for unit shifts.

Consider the probability measure
$\xi_L=\sum_i P_{L,i}\delta_{LP_{L,i}}$.
For positive integers $k$ we have
\[
 \xi_L(e^{-k\,\cdot})=
 \frac1L\int_0^L\!\int e^{-k A_{[0,L]}(z)}M_t(\dd z)\dd t .
\]
This identity follows by integrating first in $t$ against the
occupation measure. All integrands are measurable by the kernel
argument in Section~\ref{sec:dual}. A lower bound results from
using $\mathbb R$ in the exponent. An upper bound uses $[t-R,t+R]$
instead, with additive error at most $2R/L$ for the ends.
For fixed positive integers $R,k$, the ergodic theorem applied
to the two bounded path functions gives
\[
 \E e^{-kZ}\le\liminf_{L\to\infty}\xi_L(e^{-k\,\cdot})
 \le\limsup_{L\to\infty}\xi_L(e^{-k\,\cdot})
 \le \E e^{-k A_{[-R,R]}(z)}
\]
with the central tag on the right. One may apply the unit-shift
theorem to integrals over a unit interval and discard a final
fractional interval. Take the countable intersection and send
$R$ to infinity. Polynomial approximation on $[0,1]$ now gives
weak convergence of the images under $y\mapsto e^{-y}$ to the
law of $e^{-Z}$. There is no limiting mass at zero in these
images, so $\xi_L$ converges weakly to the law of $Z$.

For every $x>0$, $y\mapsto\one_{\{y>x\}}/y$, defined as zero at
zero, is bounded with only one discontinuity. The limiting law
has no atoms. On the same event of weak convergence we therefore
obtain
\[
 \frac1L\#\{i:LP_{L,i}>x\}
 =\int_{(x,\infty)}\frac{\xi_L(\dd y)}{y}
 \longrightarrow\int_x^\infty\frac{p_Z(y)}y\dd y
 =\sum_{r\ge1}e^{-\lambda_r x}.
\]
Finally, the regular radial eigenfunction at eigenvalue $\lambda$
is proportional to $J_0(\sqrt{\lambda}\,r)$, by the radial equation
$u''+u'/r+\lambda u=0$. Vanishing at $r=2$ gives precisely the
listed eigenvalues, once each in the radial subspace.
\end{proof}

One diffusion serves all window lengths. Both conclusions take the
critical limit before enlarging the window.

\section{Questions beyond the two limits}

Can one take $d_n\to0$ and $nd_n^2\to\infty$ simultaneously,
or use the analogous Mallows scaling? Theorem~\ref{th:tag}
integrates the limiting chain. Its argument would need control
of the discrete process on shrinking spatial scales.

A second question concerns fast-last Luce and reversed Mallows.
Does a folded spatial coordinate give the same sampling law after
a change of clock? Agreement of two-point functions alone cannot
settle this question. Neither reversed arrangement is covered here.
Finally, the law at each fixed temperature does not specify a
coupling across temperatures.

\section*{A note on process}
Learned Response Labs is a research collaboration between the author and AI systems. The proofs, text,
software and other artifacts of this program were primarily generated by AI coding harnesses
(OpenAI Codex and Anthropic Claude Code). Both systems reviewed earlier
arguments. The present revision used OpenAI Codex. The author designed and directed the research
program. A conversational AI system first proposed the diffusion identification, the first-interaction
comparison, the tagged moment recursion, the Bessel mixture and the heat-trace identification. \par
The decision to circulate this paper, and the judgment that the process behind it makes the results
worth a referee's time, are the author's. The results are offered as proof candidates pending external
mathematical review.

\end{document}